\documentclass[12pt]{article}
\usepackage[a4paper,margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={The sign-rank of Sylvester Hadamard matrices is \unichar{"0398}(\unichar{"221A}N)},
  pdfauthor={Kazuyuki Amano}}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}{Corollary}
\newtheorem{lemma}{Lemma}
\newcommand{\sr}{\operatorname{sr}}
\newcommand{\IP}{\mathrm{IP}}
\newcommand{\bits}{\mathbb F_2}
\newcommand{\R}{\mathbb R}
\newcommand{\pmset}{\{-1,+1\}}
\newcommand{\ind}[1]{\{0,\ldots,#1-1\}}
\title{\Large The sign-rank of Sylvester Hadamard matrices is $\Theta(\sqrt{N})$}
\author{Kazuyuki Amano\footnote{Graduate School of Informatics, Gunma University, Japan. Email: {\tt amano@gunma-u.ac.jp}}}  \date{December 2, 2026}
\begin{document}
\maketitle

\begin{abstract}
The sign-rank of a sign matrix is the least rank of a real matrix with the
same entrywise signs.
We prove that the Sylvester Hadamard matrix of order $N = 2^n$ has sign-rank
at most $2^{\lfloor n/2\rfloor}+2^{\lceil n/2\rceil}-1$.
Together with Forster's lower bound of $\sqrt{N}$, this shows that its
sign-rank is $\Theta(\sqrt{N})$.
The upper bound follows from a general result: a sign matrix partitioned into
a $p$-by-$q$ grid of rank-one blocks has sign-rank at most $p+q-1$, and this
bound is sharp for every pair of positive integers $p$ and $q$.
The construction was found by OpenAI's GPT-6.2 Astra.
\end{abstract}

\section{Introduction}
The Sylvester Hadamard matrix $H_N$ of order $N=2^n$ has rows and columns indexed by $\bits^n$ and entries
\[
                     H_N(x,y)=(-1)^{x\cdot y}.
\]
Its rows are pairwise orthogonal, so its real rank is $N$. How far can the rank drop if we are free to change the magnitude of every entry while keeping its sign? A \emph{sign matrix} is a matrix with entries in $\{-1,+1\}$. For a sign matrix $S$, the minimum rank under these changes is its \emph{sign-rank}, denoted by $\sr(S)$. Equivalently, $\sr(S)$ is the least $r$ for which there exist row vectors $u_x$ and column vectors $v_y$ in $\R^r$ with $S(x,y)\langle u_x,v_y\rangle>0$ for every $x$ and $y$.

Paturi and Simon connected this geometric dimension to unbounded-error communication complexity~\cite{PS}. The matrix $H_N$ is the communication matrix, in $\pm1$ form, of inner product modulo two, $\IP_n(x,y)=x\cdot y \bmod 2$; that is, $H_N(x,y)=(-1)^{\IP_n(x,y)}$. Forster~\cite{Forster} proved $\sr(S)\ge N/\|S\|_{\mathrm{op}}$ for every square sign matrix of order~$N$. Since $H_NH_N^{\mathsf T}=NI$, his theorem gives $\sr(H_N)\ge\sqrt N$.

Forster and Simon~\cite[Corollary~7]{FS} constructed a rank-three sign realization of $H_4$. For even~$n$, taking the $(n/2)$-fold tensor power of this realization gives $\sr(H_N)\le 3^{n/2}=N^{\log_4 3}$. They asked how far the gap between the upper and lower bounds could be closed. Alon, Moran and Yehudayoff~\cite{AMY} also discussed these tensor bounds in connection with sign-rank for general Hadamard matrices. More recently, Zhang~\cite[Theorem~20.5]{Zhang} proved $\sr(H_8)=5$ and $6\le\sr(H_{16})\le7$. Tensoring the latter realization gives $\sr(H_{2^n})=O(7^{n/4})$.

In this note, we prove an upper bound on $\sr(H_N)$ that matches Forster's lower bound up to a constant factor.
\nopagebreak[4]

\begin{theorem}\label{thm:walsh}
For every $n\ge 1$,
\[
  \sr(H_{2^n})\le 2^{\lfloor n/2\rfloor}+2^{\lceil n/2\rceil}-1.
\]
\end{theorem}

\begin{corollary}
The Sylvester Hadamard matrix $H_N$ of order $N=2^n$ satisfies
$\sr(H_N)=\Theta(\sqrt N)$. In particular,
\[
  \lim_{n\to\infty}\sr(H_{2^n})^{1/n}=\sqrt{2}.
\]
\end{corollary}

\begin{proof}
Theorem~\ref{thm:walsh} gives $\sr(H_N)=O(\sqrt N)$, and
Forster's bound~\cite[Corollary~2.2]{Forster} gives $\sr(H_N)\ge\sqrt N$.
Taking $n$th roots and using $N=2^n$ yields the limit.
\end{proof}

The construction uses the two halves of an input in different ways. Split the row input as $(a,b)$ and the column input as $(d,c)$. On fixing $a$ and $c$, the sign $(-1)^{a\cdot d+b\cdot c}$ is the product of a function of the row and a function of the column. The resulting grid has about $\sqrt N$ row groups and $\sqrt N$ column groups. The next section shows how to realize such a grid in a dimension bounded by the \emph{sum} of the two group counts.

\section{A sharp bound for rank-one blocks}
Let $I_p=\ind{p}$ and $I_q=\ind{q}$.
Every rank-one sign matrix $S$ can be written as
$S=\alpha\beta^{\mathsf T}$ for sign vectors $\alpha$ and $\beta$.
Indeed, if $S=ab^{\mathsf T}$ is a real rank-one factorization, then
$S_{rc}=\operatorname{sgn}(a_r)\operatorname{sgn}(b_c)$.

\begin{theorem}\label{thm:grid}
Suppose the rows of an $m\times\ell$ sign matrix are partitioned into $p$ groups and its columns into $q$ groups. If each of the $pq$ blocks has rank one, the matrix has sign-rank at most $p+q-1$. For every $p,q\ge1$, the bound is attained by a matrix with such a partition for some choice of $m,\ell$.
\end{theorem}

To prove the upper bound, we reduce to the sign matrix $W_{p,q}$ defined by
\begin{equation}\label{eq:index}
 W_{p,q}\big((i,\sigma),(j,\tau)\big)=\sigma_j\tau_i,\qquad
 (i,\sigma)\in I_p\times\pmset^{I_q},\quad
 (j,\tau)\in I_q\times\pmset^{I_p}.
\end{equation}

Let $S$ satisfy the hypotheses of Theorem~\ref{thm:grid}. For each block $(i,j)$,
write $S_{rc}=\alpha_r^{(i,j)}\beta_c^{(i,j)}$ using sign vectors
$\alpha^{(i,j)}$ and $\beta^{(i,j)}$. Label each row $r$ in group $i$
by $(i,\sigma)$, where $\sigma_j=\alpha_r^{(i,j)}$ for every $j\in I_q$,
and each column $c$ in group $j$ by $(j,\tau)$, where
$\tau_i=\beta_c^{(i,j)}$ for every $i\in I_p$. The entry of $W_{p,q}$
at these labels is $\sigma_j\tau_i=S_{rc}$. Thus $S$ is obtained from
$W_{p,q}$ by selecting rows and columns, with repetitions allowed.
The corresponding vectors in any sign realization of $W_{p,q}$
therefore realize $S$ in the same dimension, so $\sr(S)\le\sr(W_{p,q})$.

\begin{lemma}\label{lem:upper}
$\sr(W_{p,q})\le p+q-1$.
\end{lemma}

\begin{proof}
Index the $p+q-1$ coordinates by $s=0,\ldots,p+q-2$. At $s=i+j$,
the row can supply $\sigma_{s-i}=\sigma_j$ and the column can supply
$\tau_{s-j}=\tau_i$. We give the row weights centered at $2i$ and the
column weights centered at $2j$ so that their product peaks at $s=i+j$.
Extend $\sigma$ and $\tau$ by zero outside their index sets and define
\begin{equation}\label{eq:factors}
 u_{i,\sigma}(s)=\sigma_{s-i}\,2^{-(s-2i)^2},\qquad
 v_{j,\tau}(s)=\tau_{s-j}\,2^{-(s-2j)^2}.
\end{equation}
Completing the square gives
\[
 2^{-(s-2i)^2-(s-2j)^2}
       =4^{-(i-j)^2}\,4^{-(s-i-j)^2}.
\]
Hence
\[
 \langle u_{i,\sigma},v_{j,\tau}\rangle
   =4^{-(i-j)^2}\sum_{s}\sigma_{s-i}\tau_{s-j}\,4^{-(s-i-j)^2}.
\]
The prefactor is positive. The term at $s=i+j$ equals $\sigma_j\tau_i\in\{-1,+1\}$. Every other term has $\delta=s-i-j\ne0$, absolute value at most $4^{-\delta^2}$, and distinct terms have distinct values of $\delta$. So all remaining terms together have absolute value at most
\[
      2\sum_{\delta=1}^{\infty}4^{-\delta^2}
          \ \le\ 2\sum_{\delta=1}^{\infty}4^{-\delta}=\tfrac23<1.
\]
Therefore $\langle u_{i,\sigma},v_{j,\tau}\rangle$ has sign $\sigma_j\tau_i$ for every row and column of $W_{p,q}$.
\end{proof}

The reduction to $W_{p,q}$ and Lemma~\ref{lem:upper} prove the upper bound in
Theorem~\ref{thm:grid}.

\begin{proof}[Proof of Theorem~\ref{thm:walsh}]
Put $k=\lfloor n/2\rfloor$. Write the row as $(a,b)$ and the column as $(d,c)$ with $a,d\in\bits^k$ and $b,c\in\bits^{n-k}$. Group rows by $a$ and columns by $c$. Within block $(a,c)$ the entry is
\[
 (-1)^{b\cdot c}\,(-1)^{a\cdot d}.
\]
The first factor depends only on the row within the block, and the second only on the column. 
Applying Theorem~\ref{thm:grid} with $p=2^k$ and $q=2^{n-k}$
gives the stated bound.
\end{proof}

For example, $H_{64}$ has eight row groups and eight column groups, so the construction uses fifteen coordinates for the entire matrix. The vectors in~\eqref{eq:factors} have dyadic rational coordinates, each zero or of the form $\pm 2^{-t}$ for an integer $t\ge0$. Multiplying each vector by a suitable power of two clears its denominators and preserves the signs of all inner products, so integer vectors suffice. Their entries are, however, as large as $2^{\Theta((p+q)^2)}$, which is $2^{\Theta(N)}$ for $H_N$ with the balanced split. We make no claim about margins.

\begin{proof}[Proof of sharpness]
Take $m=p\,2^q$ and $\ell=q\,2^p$. By~\eqref{eq:index}, grouping the rows of $W_{p,q}$ by $i$ and its columns by $j$ gives a $p$-by-$q$ grid of rank-one blocks. We show $\sr(W_{p,q})\ge p+q-1$ by induction on $p$, simultaneously for all $q\ge1$.

For $p=1$, consider the $q$ columns $(j,\tau)$ with $\tau_0=+1$, $j\in I_q$. As the row $(0,\sigma)$ varies, the required signs $\sigma_j$ realize every sign pattern on these columns. Their vectors in any sign realization must be linearly independent. Indeed, suppose $\sum_j c_jv_j=0$ is a nontrivial dependence. Choose a row $(0,\sigma)$ with $\sigma_j=\operatorname{sign}(c_j)$ whenever $c_j\ne0$. Then $\sum_j c_j\langle u_{0,\sigma},v_j\rangle=\sum_j|c_j|\,|\langle u_{0,\sigma},v_j\rangle|>0$, contradicting $\sum_j c_jv_j=0$.

For $p>1$, take a realization in $\R^D$ by vectors $u_{i,\sigma}$ and $v_{j,\tau}$, and write $u=u_{p-1,\mathbf 1}$, where $\mathbf 1\in\pmset^{I_q}$ is the all-positive vector. The required sign of $\langle u,v_{j,\tau}\rangle$ is $\tau_{p-1}$. For $\tau'\in\pmset^{I_{p-1}}$, write $(\tau',\pm1)\in\pmset^{I_p}$ for the extensions by $\tau_{p-1}=\pm1$. The vectors $v_{j,(\tau',+1)}$ and $v_{j,(\tau',-1)}$ have inner products of opposite signs with $u$, so the segment joining them meets $u^\perp$ at an interior point $w_{j,\tau'}$. On every row $(i,\sigma)$ with $i<p-1$, both endpoints have the same required sign $\sigma_j\tau'_i$, so $w_{j,\tau'}$ retains that sign. Let $\pi$ be the orthogonal projection onto $u^\perp$, which has dimension $D-1$ because $u\ne0$. Since $w_{j,\tau'}\in u^\perp$, we have $\langle \pi u_{i,\sigma},w_{j,\tau'}\rangle=\langle u_{i,\sigma},w_{j,\tau'}\rangle$. The vectors $\pi u_{i,\sigma}$ ($i<p-1$) and $w_{j,\tau'}$ therefore give a realization of $W_{p-1,q}$ in dimension $D-1$.

By the induction hypothesis, $D-1\ge(p-1)+q-1$, so $D\ge p+q-1$. This completes the induction and hence the proof of sharpness.
\end{proof}

The projection step in the sharpness proof is the real-vector form of contraction, used by Zhang~\cite[Proposition~20.4]{Zhang} for Sylvester matrices.

Theorem~\ref{thm:grid} also gives a general upper bound for tensor products of sign matrices. If $A$ has size $m_1\times\ell_1$ and $B$ has size $m_2\times\ell_2$, then
\begin{equation}\label{eq:tensor}
        \sr(A\otimes B)\le \min\{m_1+\ell_2-1,\,\ell_1+m_2-1\}.
\end{equation}
Indeed, $(A\otimes B)_{(i,u),(j,v)}=A_{ij}B_{uv}$. Fixing $i$ and $v$ gives a rank-one block, as does fixing $u$ and $j$. If $K$ is any fixed Hadamard matrix of order $h\ge2$, apply~\eqref{eq:tensor} with $A=K^{\otimes\lfloor t/2\rfloor}$ and $B=K^{\otimes\lceil t/2\rceil}$, where $K^{\otimes0}=(1)$. Since $K^{\otimes t}$ is itself Hadamard, Forster's bound gives
\[
 h^{t/2}\le\sr(K^{\otimes t})\le
 h^{\lfloor t/2\rfloor}+h^{\lceil t/2\rceil}-1,
 \qquad
 \lim_{t\to\infty}\sr(K^{\otimes t})^{1/t}=\sqrt h .
\]

For even $n$, Theorem~\ref{thm:walsh} and Forster's lower bound give $\sqrt N\le\sr(H_N)\le2\sqrt N-1$. Closing this asymptotic factor-of-two gap remains open.

\section*{Use of AI}
OpenAI's GPT-6.2 Astra found the construction and helped develop the proofs and prepare the initial draft of the manuscript.
The author then revised the manuscript for readability and carried out the final proofreading
with assistance from GPT-6.2 Sol and Anthropic's Claude Sonnet 5.5.

\end{document}